\documentclass[11pt]{amsart}

\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing,arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{observation}[theorem]{Observation}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{observation}{Observation}{Observations}
\crefname{problem}{Problem}{Problems}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\tr}{\operatorname{tr}}

\DeclareMathOperator{\GHD}{GHD}

\title{The homogeneous dual Ramsey theorem}

\author{Romain Bourneuf}
\address{Univ. Bordeaux, CNRS, Bordeaux INP, LaBRI, UMR 5800, F-33400 Talence, France}
\email{romain.bourneuf@ens-lyon.fr}

\author{Antonin Kiladjian}
\address{Univ. Lyon, ENS de Lyon, UCBL, CNRS, LIP, France}
\email{antonin.kiladjian@ens-lyon.fr}

\author{Stéphan Thomassé}
\address{Univ. Lyon, ENS de Lyon, UCBL, CNRS, LIP, France}
\email{stephan.thomasse@ens-lyon.fr}


\date{\today}

\begin{document}

\begin{abstract}
The dual Ramsey theorem of Graham and Rothschild states that for every finite colouring of the $k$-partitions of a large enough finite set there is an $m$-partition all of whose coarsenings into $k$ classes have the same colour. Kechris, Sokić and Todorčević asked whether the theorem remains true when all partitions are required to be equipartitions. We prove that it does whenever $k$ divides $m$. Equivalently, the class of finite homogeneous measure algebras has the Ramsey property. The proof reserves a few small sets in the ground set, uses Pálvölgyi's dense block theorem to make the colour of an equipartition depend only on how it groups these sets, and then applies the Graham--Rothschild theorem to the reserved sets. Combined with reductions from our earlier work, this also settles our multi-profile dual Ramsey conjecture and our near-spanning radial Ramsey conjecture for Hamming cubes.
\end{abstract}

\maketitle

\begin{center}
\fbox{\parbox{0.94\textwidth}{\small\raggedright\textbf{Note.} The proof in this paper was found by ChatGPT Astra 6.3, and the paper was written by Claude. We have not yet proofread any part of it. We are organising a collaboration to understand these results, to try to extend them and to produce a high-quality, human-written exposition. Researchers who are interested are invited to contact us by email at \href{mailto:romain.bourneuf@ens-lyon.fr}{\texttt{romain.bourneuf@ens-lyon.fr}}, \href{mailto:antonin.kiladjian@ens-lyon.fr}{\texttt{antonin.kiladjian@ens-lyon.fr}} or \href{mailto:stephan.thomasse@ens-lyon.fr}{\texttt{stephan.thomasse@ens-lyon.fr}}.}}
\end{center}

\section{Introduction}

For a positive integer $N$ write $[N]=\{1,\dots,N\}$. A \emph{$k$-partition} of a set is a partition into exactly $k$ nonempty classes; classes are unordered. A $k$-partition of an $N$-element set is a \emph{$k$-equipartition} if all its classes have size $N/k$. A partition $Q$ is a \emph{coarsening} of a partition $P$ if every class of $P$ is contained in a class of $Q$.

\subsection{Background}
The dual Ramsey theorem of Graham and Rothschild is one of the cornerstones of structural Ramsey theory.

\begin{theorem}[Graham--Rothschild~\cite{GR71}]\label{thm:GR}
For all integers $1\le k\le m$ and $r\ge 1$ there is $t\ge m$ such that for every $r$-colouring of the $k$-partitions of $[t]$ there is an $m$-partition $E$ of $[t]$ all of whose $k$-partition coarsenings have the same colour.
\end{theorem}

Through the correspondence of Kechris, Pestov and Todorčević~\cite{KPT05} between Ramsey classes and extreme amenability, statements of this kind govern the topological dynamics of automorphism groups. Kechris, Sokić and Todorčević~\cite{KST17} developed this programme for measure algebras. There, finite subalgebras play the role of partitions, and subalgebras in which all atoms have the same measure correspond to equipartitions. This led them to ask whether \cref{thm:GR} holds when all partitions are required to be equipartitions~\cite[Problems~1.3 and~7.3]{KST17}. In the language of measure algebras, this is the Ramsey property of the class of finite homogeneous measure algebras~\cite[Section~7]{KST17}.

\subsection{Our results}
We answer this question positively.

\begin{theorem}\label{thm:main}
Let $1\le k\le m$ be integers with $k\mid m$, and let $r\ge 1$. There is a positive integer $N$, divisible by $m$, such that for every $r$-colouring of the $k$-equipartitions of $[N]$ there is an $m$-equipartition $P$ of $[N]$ all of whose $k$-equipartition coarsenings have the same colour.
\end{theorem}

The $k$-equipartition coarsenings of an $m$-equipartition $P$ are obtained by splitting the $m$ classes of $P$ into $k$ groups of $m/k$ classes each and taking unions. For $m=4$ and $k=2$, \cref{thm:main} asks for four classes of size $N/4$ such that the three ways of pairing them all give bipartitions of the same colour. \Cref{thm:GR}, applied after extending the colouring arbitrarily to all bipartitions, provides four classes for which all seven bipartitions that they generate have the same colour, but nothing prevents these classes from having sizes for which no balanced bipartition is among them. Controlling the sizes is the whole difficulty.

\Cref{thm:main} was also stated as Conjecture~7 in our earlier work~\cite{BKT26}, where we arrived at it from learning theory. A partial matrix with entries in $\{0,1,\star\}$ represents a partial concept class~\cite{AHHM21}, and a \emph{disambiguation} replaces every $\star$ by $0$ or $1$; a central question is how much the VC-dimension must grow in the process~\cite{AHHM21,CHHH23}. In~\cite{BKT26} we proved that every disambiguation of the Gap Hamming partial matrix has unbounded VC-dimension. We related such statements to a Ramsey property of Hamming cubes~\cite[Conjecture~6]{BKT26}, which we derived from \cref{thm:main}. We also formulated versions of \cref{thm:main} with arbitrary rational proportions~\cite[Conjectures~27 and~30]{BKT26} and showed that these are equivalent to it. By \cref{thm:main} all of these conjectures are now theorems; we state them in \cref{sec:consequences}.

\subsection{Overview of the proof}
We reserve $t$ small disjoint sets $H_1,\dots,H_t$ in the ground set and divide the rest into \emph{cells}. Our goal is a situation in which the colour of a $k$-equipartition assembled from these pieces depends only on how it groups the reserved sets, that is, on a $k$-partition of the index set $[t]$. Once this is achieved, \cref{thm:GR} applied to $[t]$ produces an $m$-partition of the reserved sets, and we complete it to an $m$-equipartition by distributing the cells. Since the reserved sets are small, the class sizes impose no constraint at this stage.

We reach this situation by treating the $k$-partitions $\sigma$ of $[t]$ one at a time. Once $\sigma$ is fixed, the only remaining freedom is how the cells are distributed among the $k$ classes, which is a word over $[k]$ with prescribed letter counts. Pálvölgyi's dense block theorem (\cref{thm:DB}) provides a substitution on which the colour does not depend on the word: it groups the cells into blocks that must receive the same letter, and fixes the letters of the remaining cells. We merge each block into a single new cell, and add each cell with a fixed letter to a reserved set that $\sigma$ places in the class of that letter (\cref{fig:step}). Afterwards the only freedom left is the choice of letters for the new cells, and the colour does not depend on it. The $k$-partitions of $[t]$ treated earlier are not affected, since for them the cells that were added to reserved sets were free anyway.

The delicate point is bookkeeping. To continue with the next $k$-partition of $[t]$, all reserved sets must again have the same size, so the number of fixed cells of each letter must be exactly right. \Cref{lem:exact} provides this, and it is the reason why we need a \emph{dense} block theorem.

\subsection{Related work}
Kechris, Sokić and Todorčević~\cite[Remark~7.5]{KST17} report a computer verification, due to T.~Wang, of the case $r=2$, $k=2$, $m=4$, with $N=8$. Mijares~\cite{Mij19} proposed an approach to \cref{thm:main} via the Carlson--Simpson theorem. Its final step uses an equality $n(X)=n$ between two integers defined in~\cite{Mij19}, which does not hold in general (for $k=2$ and $m=4$ one has $n=4$ and $n(X)=8$), and we listed the problem as open in~\cite{BKT26}.

The dense block theorem has its roots in Euclidean Ramsey theory. Kříž~\cite{Kri91} proved that finite sets with a solvable transitive group of symmetries are Ramsey. Leader, Russell and Walters~\cite{LRW12} formulated the block sets conjecture, which implies that every transitive set is Ramsey; see also~\cite{ILW26}. Pálvölgyi~\cite{Pal26a,Pal26b} proved dense block theorems, in which almost all coordinates are active. In~\cite{BKT26} we used the dense block theorem of~\cite{Pal26a} to prove our Gap Hamming result directly.

\subsection{Organisation}
\Cref{sec:prelim} states the dense block theorem and derives the version with exact letter counts. \Cref{sec:proof} proves \cref{thm:main}. \Cref{sec:consequences} states the consequences for profiles and Hamming cubes, and \cref{sec:remarks} closes with open problems.

\section{Words and the dense block theorem}\label{sec:prelim}

For a vector $R=(R_1,\dots,R_k)\in\Z_{\ge 0}^k$ let $|R|=\sum_\ell R_\ell$, and let $X_R$ be the set of words $x=x_1\cdots x_{|R|}$ over the alphabet $[k]$ in which each letter $\ell$ occurs exactly $R_\ell$ times. We call $R$ the \emph{content} of these words and write $\cont(x)=R$. The symmetric group $S_L$, where $L=|R|$, acts transitively on $X_R$ by permuting positions, $(g\cdot x)_p=x_{g^{-1}(p)}$. We identify a tuple $(y^1,\dots,y^n)\in(X_R)^n$ with the concatenated word $y^1\cdots y^n$, which lies in $X_{nR}$.

\begin{theorem}[Dense block theorem; Pálvölgyi~\cite{Pal26a,Pal26b}]\label{thm:DB}
Let $R\in\Z_{\ge0}^k$ with $L=|R|\ge 1$, let $r\ge1$ and $0<\delta<1$. There are integers $n\ge b\ge(1-\delta)n$ such that for every $r$-colouring of $(X_R)^n$ there are a set $I\subseteq[n]$ of size $b$, permutations $g_i\in S_L$ for $i\in I$ and words $y^i\in X_R$ for $i\notin I$ such that the tuples
\[
\Phi(x)=(\Phi(x)_1,\dots,\Phi(x)_n),\qquad \Phi(x)_i=\begin{cases} g_i\cdot x & \text{if } i\in I,\\ y^i & \text{if } i\notin I,\end{cases}
\]
have the same colour for all $x\in X_R$.
\end{theorem}

\Cref{thm:DB} is the dense block property $\mathrm{DB}(S_L\curvearrowright X_R)$ with one variable, in the sense of~\cite[Definition~9]{Pal26a}; note that $n$ and $b$ depend only on $R$, $r$ and $\delta$. For solvable groups the dense block property is~\cite[Theorem~11]{Pal26a}. The symmetric group, which is not solvable for $L\ge5$, is covered by~\cite[Lemma~3.1 and Proposition~3.4]{Pal26b}, which reduce it to $2$-groups.

We need a version of \cref{thm:DB} in which the numbers of fixed letters are prescribed exactly. A \emph{substitution} in $L$ variables is a word $T$ over the alphabet $[k]\cup\{z_1,\dots,z_L\}$. The letters of $T$ from $[k]$ are its \emph{constants}. For a word $x=x_1\cdots x_L$ over $[k]$, $T(x)$ is the word obtained from $T$ by replacing every occurrence of $z_p$ by $x_p$.

\begin{lemma}[Exact fixed letters]\label{lem:exact}
Let $R\in\Z_{\ge0}^k$ with $L=|R|\ge1$, let $F\in\Z_{\ge1}^k$ and $r\ge1$. There is an integer $b\ge1$ such that for every $r$-colouring of $X_{b(R+F)}$ there is a substitution $T$ in $L$ variables with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item each variable $z_1,\dots,z_L$ occurs exactly $b$ times in $T$;
\item for each $\ell\in[k]$, exactly $bF_\ell$ constants of $T$ are equal to $\ell$;
\item the words $T(x)$, $x\in X_R$, all have the same colour.
\end{enumerate}
\end{lemma}

By (i) and (ii), $\cont(T(x))=b\cont(x)+bF$, so $T(x)\in X_{b(R+F)}$ for $x\in X_R$.

\begin{proof}
Let $n\ge b$ be given by \cref{thm:DB} for $R$, $r$ and $\delta=1/(L+1)$. From $b\ge(1-\delta)n=nL/(L+1)$ we get $(n-b)L\le b$. Hence, since $F_\ell\ge1$ and $R_\ell\le L$,
\[
d_\ell:=bF_\ell-(n-b)R_\ell\ \ge\ b-(n-b)L\ \ge\ 0\qquad(\ell\in[k]).
\]
Fix a word $u\in X_d$, where $d=(d_1,\dots,d_k)$. Given an $r$-colouring of $X_{b(R+F)}$, colour $(y^1,\dots,y^n)\in(X_R)^n$ by the colour of the word $y^1\cdots y^n u$; this word has content $nR+d=b(R+F)$. Let $I$, $g_i$, $y^i$ be given by \cref{thm:DB}, and let $T$ be the substitution $\Phi(z)\,u$, where $z=z_1\cdots z_L$; that is, $T$ is the concatenation of the words $g_i\cdot z$ for $i\in I$ and $y^i$ for $i\notin I$, in the order of $i\in[n]$, followed by $u$. Each of the $b$ words $g_i\cdot z$ contains every variable once, which gives (i). The constants of $T$ are the letters of the $n-b$ words $y^i$ and of $u$, so the letter $\ell$ occurs $(n-b)R_\ell+d_\ell=bF_\ell$ times among them, which gives (ii). Finally $T(x)=\Phi(x)\,u$, so (iii) is the conclusion of \cref{thm:DB}.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

If $k=m$ there is nothing to prove, so we assume $k<m$; in particular $m\ge2$. Fix $r$, and let $t\ge m$ be given by \cref{thm:GR} for $k$, $m$ and $r$. Let $\sigma_1,\dots,\sigma_s$ be the $k$-partitions of $[t]$, and put
\[
W=m(s+1)t .
\]
The ground set will consist of $W$ units of equal size $U$, to be chosen later.

\subsection{Configurations}

\begin{definition}
Let $\Omega$ be a finite set. A \emph{configuration} on $\Omega$ consists of pairwise disjoint nonempty sets $H_1,\dots,H_t\subseteq\Omega$, the \emph{reserved sets}, together with a partition of $\Omega\setminus(H_1\cup\dots\cup H_t)$ into \emph{cells}. A partition $Q$ of $\Omega$ is \emph{compatible} with the configuration if every reserved set and every cell is contained in a class of $Q$. Its \emph{trace} $\tr(Q)$ is then the partition of $[t]$ in which $a$ and $a'$ belong to the same class if and only if $H_a$ and $H_{a'}$ lie in the same class of $Q$.
\end{definition}

Fix an $r$-colouring $\chi$ of the $k$-equipartitions of $\Omega$. A $k$-partition $\sigma$ of $[t]$ is \emph{settled} in a configuration if all compatible $k$-equipartitions of $\Omega$ with trace $\sigma$ have the same colour. A configuration $\cC'$ is obtained from $\cC$ by \emph{merging} if each reserved set of $\cC'$ is the union of the corresponding reserved set of $\cC$ and some cells of $\cC$, and each cell of $\cC'$ is a union of cells of $\cC$.

\begin{observation}\label{obs:monotone}
If $\cC'$ is obtained from $\cC$ by merging, then every partition compatible with $\cC'$ is compatible with $\cC$ and has the same trace in both. Hence every $k$-partition of $[t]$ that is settled in $\cC$ is settled in $\cC'$.
\end{observation}

\subsection{Settling one partition}
The following lemma settles one more $k$-partition of $[t]$ while every reserved set grows by exactly one unit.

\begin{lemma}\label{lem:step}
Let $\sigma$ be a $k$-partition of $[t]$ and let $1\le j\le s$ and $q\ge1$ be integers. There is an integer $b\ge1$ with the following property. Let $U$ be a multiple of $bq$, let $\Omega$ be a set of size $WU$ with an $r$-colouring $\chi$ of its $k$-equipartitions, and let $\cC$ be a configuration on $\Omega$ whose reserved sets have size $jU$ and whose cells have size $U/(bq)$. Then there is a configuration $\cC'$, obtained from $\cC$ by merging, whose reserved sets have size $(j+1)U$, whose cells have size $U/q$, and in which $\sigma$ is settled.
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.56cm,y=0.56cm,font=\small]
  \tikzset{res/.style={draw,fill=gray!25},
           one/.style={draw,fill=blue!18},
           two/.style={draw,fill=orange!30},
           var/.style={draw,fill=white}}
  % ---- top row: configuration C
  \node[anchor=east] at (-0.4,0.5) {$\cC$};
  \foreach \a/\x in {1/0,2/2.5,3/5}{
    \draw[res] (\x,0) rectangle ++(2,1); \node at (\x+1,0.5) {$H_{\a}$};}
  \foreach \lab/\sty [count=\i from 0] in
    {z_1/var,1/one,z_2/var,2/two,z_3/var,1/one,z_2/var,1/one,z_1/var,2/two,1/one,z_3/var}{
    \draw[\sty] (7.5+\i,0) rectangle ++(1,1);
    \node[font=\scriptsize] at (8+\i,0.5) {$\lab$};}
  \draw[decorate,decoration={brace,amplitude=4pt,mirror}] (7.5,-0.15) -- (19.5,-0.15)
    node[midway,below=5pt,font=\scriptsize] {cells of $\cC$, labelled by the substitution $T$};
  % ---- arrow
  \draw[-{Latex},thick] (13.25,-1.8) -- (13.25,-3.0);
  % ---- bottom row: configuration C'
  \begin{scope}[yshift=-2.4cm]
  \node[anchor=east] at (-0.4,0.5) {$\cC'$};
  \foreach \a/\x/\sty/\lab in {1/0/one/1,2/4.5/one/1,3/9/two/2}{
    \draw[res] (\x,0) rectangle ++(2,1); \node at (\x+1,0.5) {$H_{\a}$};
    \draw[\sty] (\x+2,0) rectangle ++(1,1); \node[font=\scriptsize] at (\x+2.5,0.5) {$\lab$};
    \draw[\sty] (\x+3,0) rectangle ++(1,1); \node[font=\scriptsize] at (\x+3.5,0.5) {$\lab$};}
  \foreach \p/\x in {1/13.5,2/16,3/18.5}{
    \draw[var] (\x,0) rectangle ++(2,1); \node at (\x+1,0.5) {$Z_{\p}$};}
  \end{scope}
\end{tikzpicture}
\caption{One application of \cref{lem:step}, schematically, for $t=3$, $k=2$, $\sigma=\{\{1,2\},\{3\}\}$, $b=2$ and $q=1$. The four cells carrying the constant $1$ are shared between $H_1$ and $H_2$, the two cells carrying the constant $2$ join $H_3$, and the two cells carrying each variable $z_p$ merge into a new cell $Z_p$. Every reserved set grows by $bq=2$ old cells, that is, by one unit. A compatible bipartition of $\cC'$ with trace $\sigma$ is determined by the letters given to $Z_1,Z_2,Z_3$, and its colour does not depend on them.}
\label{fig:step}
\end{figure}

\begin{proof}
Write $\sigma_{(1)},\dots,\sigma_{(k)}$ for the classes of $\sigma$ in some fixed order, and $h_\ell=|\sigma_{(\ell)}|\ge1$. Define $R,F\in\Z^k$ by
\[
R_\ell=q\Bigl(\frac Wk-(j+1)h_\ell\Bigr),\qquad F_\ell=qh_\ell .
\]
These are integers since $k\mid m\mid W$. Moreover $F_\ell\ge1$, and $R_\ell\ge0$ because $W/k\ge W/m=(s+1)t\ge(j+1)h_\ell$. Finally $|R|=q(W-(j+1)t)\ge W-(s+1)t=(m-1)(s+1)t\ge1$. Let $b$ be given by \cref{lem:exact} for $R$, $F$ and $r$.

Now let $U$, $\Omega$, $\chi$ and $\cC$ be as in the statement, put $c=U/(bq)$ for the size of a cell, and enumerate the cells of $\cC$. For a word $w$ over $[k]$ with one letter for each cell, let $Q_w$ be the partition of $\Omega$ whose $\ell$-th class consists of the reserved sets $H_a$ with $a\in\sigma_{(\ell)}$ and the cells whose letter in $w$ is $\ell$. This class has size $jUh_\ell+c\cdot(\text{number of letters }\ell\text{ in }w)$, and
\[
\frac{WU/k-jUh_\ell}{c}=bq\Bigl(\frac Wk-jh_\ell\Bigr)=b(R_\ell+F_\ell).
\]
Therefore $Q_w$ is a $k$-equipartition precisely when $w\in X_{b(R+F)}$, and every compatible $k$-equipartition with trace $\sigma$ is $Q_w$ for exactly one such $w$. Colour $w\in X_{b(R+F)}$ by $\chi(Q_w)$ and let $T$ be the substitution given by \cref{lem:exact}. We obtain $\cC'$ from $\cC$ as follows (see \cref{fig:step}).
\begin{itemize}
\item For each variable $z_p$, merge the $b$ cells at the positions of $z_p$ in $T$ into a single new cell. It has size $bc=U/q$.
\item For each $\ell$, the $bF_\ell=bqh_\ell$ cells at positions where $T$ has the constant $\ell$ are split into $h_\ell$ groups of $bq$ cells, and one group is added to each reserved set $H_a$ with $a\in\sigma_{(\ell)}$. Each such $H_a$ grows by $bqc=U$ elements.
\end{itemize}
By (i) and (ii) of \cref{lem:exact} every cell of $\cC$ is used exactly once, so $\cC'$ is a configuration obtained from $\cC$ by merging, with reserved sets of size $(j+1)U$ and cells of size $U/q$.

Let $Q'$ be a compatible $k$-equipartition of $\cC'$ with trace $\sigma$. By \cref{obs:monotone} it is a compatible $k$-equipartition of $\cC$ with trace $\sigma$, so $Q'=Q_w$ for some $w\in X_{b(R+F)}$. At every position where $T$ has the constant $\ell$, the cell lies in a reserved set of $\cC'$ indexed by an element of $\sigma_{(\ell)}$, so $w$ has the letter $\ell$ there. The $b$ positions of a variable $z_p$ form a single cell of $\cC'$, so $w$ has the same letter $x_p$ at all of them. Thus $w=T(x)$ with $x=x_1\cdots x_L$. Comparing contents, $b(R+F)=\cont(T(x))=b\cont(x)+bF$, so $x\in X_R$. By (iii) of \cref{lem:exact}, $\chi(Q')$ does not depend on $Q'$, that is, $\sigma$ is settled in $\cC'$.
\end{proof}

\subsection{Completing the proof}
We choose the integers $b_s,b_{s-1},\dots,b_1$ in this order. Put $q_s=1$, and for $j=s,s-1,\dots,1$ let $b_j$ be the integer given by \cref{lem:step} for $\sigma_j$, $j$ and $q_j$, and put $q_{j-1}=b_jq_j$. Let
\[
U=q_0=b_1b_2\cdots b_s\qquad\text{and}\qquad N=WU .
\]
Then $N$ is divisible by $m$, and $q_{j-1}=b_j\cdots b_s$ divides $U$ for every $j$.

Let $\chi$ be an $r$-colouring of the $k$-equipartitions of $[N]$. Let $\cC_0$ be the configuration on $[N]$ whose reserved sets are $t$ disjoint sets of size $U$ and whose cells are singletons; the cells have size $1=U/q_0$. For $j=1,\dots,s$ in turn, the configuration $\cC_{j-1}$ has reserved sets of size $jU$ and cells of size $U/q_{j-1}=U/(b_jq_j)$, and $U$ is a multiple of $b_jq_j$. \Cref{lem:step} therefore gives a configuration $\cC_j$, obtained from $\cC_{j-1}$ by merging, with reserved sets of size $(j+1)U$, cells of size $U/q_j$, and $\sigma_j$ settled. By \cref{obs:monotone}, $\sigma_1,\dots,\sigma_{j-1}$ remain settled.

In the final configuration $\cC_s$ every $k$-partition of $[t]$ is settled, every reserved set has size $(s+1)U$, and there are $W-(s+1)t$ cells, each of size $U$. For a $k$-partition $\tau$ of $[t]$ let $d(\tau)$ be the common colour of the compatible $k$-equipartitions with trace $\tau$ (and $d(\tau)=1$ if there is none). By the choice of $t$, there is an $m$-partition $E$ of $[t]$, with classes $E_1,\dots,E_m$, such that $d(\tau)$ is the same for all $k$-partitions $\tau$ coarsening $E$.

Since $W/m=(s+1)t\ge(s+1)|E_i|$ and $\sum_i\bigl(W/m-(s+1)|E_i|\bigr)=W-(s+1)t$, we may form an $m$-partition $P$ of $[N]$ whose $i$-th class is the union of the reserved sets $H_a$, $a\in E_i$, and of $W/m-(s+1)|E_i|$ cells, using every cell exactly once. Its $i$-th class has size $(s+1)U|E_i|+U\bigl(W/m-(s+1)|E_i|\bigr)=N/m$, so $P$ is an $m$-equipartition. It is compatible with $\cC_s$ and has trace $E$.

Let $Q$ be a $k$-equipartition coarsening $P$. Then $Q$ is compatible with $\cC_s$, and $\tr(Q)$ is a coarsening of $E$. Every class of $Q$ contains a class of $P$, hence a reserved set, so $\tr(Q)$ has exactly $k$ classes. Since $\tr(Q)$ is settled, $\chi(Q)=d(\tr(Q))$, and this colour is the same for all $k$-partitions coarsening $E$. This proves \cref{thm:main}. \qed

\begin{remark}\label{rem:multiples}
If the conclusion of \cref{thm:main} holds for $N$, it holds for every multiple $N'$ of $N$. Replace each element of $[N]$ by a block of $N'/N$ elements of $[N']$, and colour an equipartition of $[N]$ by the colour of its blow-up. The $k$-equipartition coarsenings of the blow-up of $P$ are exactly the blow-ups of the $k$-equipartition coarsenings of $P$.
\end{remark}

\section{Profiles and Hamming cubes}\label{sec:consequences}

\subsection{Prescribed proportions}
List the classes of a partition of $[N]$ in increasing order of their least elements. Its \emph{profile} is the vector of its class sizes divided by $N$, and a partition with profile $\alpha$ is an \emph{$\alpha$-partition}. A profile $\beta=(\beta_1,\dots,\beta_m)$ \emph{refines} a profile $\alpha=(\alpha_1,\dots,\alpha_k)$ if there is a surjection $f\colon[m]\to[k]$, in which the first occurrences of $1,\dots,k$ appear in this order, such that $\alpha_\ell=\sum_{a\in f^{-1}(\ell)}\beta_a$ for every $\ell$.

\begin{theorem}[Multi-profile dual Ramsey theorem; {\cite[Conjecture~27]{BKT26}}]\label{thm:profiles}
Let $\beta$ be a profile refining each of the profiles $\alpha^{(1)},\dots,\alpha^{(p)}$, and let $r\ge1$. There is an integer $N$ such that for all $r$-colourings $c_i$ of the $\alpha^{(i)}$-partitions of $[N]$, $i\in[p]$, there is a $\beta$-partition $P$ of $[N]$ such that, for each $i$, all coarsenings of $P$ with profile $\alpha^{(i)}$ have the same $c_i$-colour.
\end{theorem}

\begin{proof}
By~\cite[Corollary~33]{BKT26}, \cref{thm:main} implies \cref{thm:profiles}.
\end{proof}

The case $p=1$ is the profile dual Ramsey conjecture~\cite[Conjecture~30]{BKT26}, and the case $p=1$, $\alpha=(1/k,\dots,1/k)$, $\beta=(1/m,\dots,1/m)$ is \cref{thm:main}.

The argument of \cref{sec:proof} also proves \cref{thm:profiles} directly. Let $k_i$ be the length of $\alpha^{(i)}$. One takes $W$ such that all numbers $W\alpha^{(i)}_\ell$ and $W\beta_a$ are integers greater than $(s+1)t$, where $s$ now counts the pairs $(i,\sigma)$ with $\sigma$ a $k_i$-partition of $[t]$, and settles these pairs one at a time. Two points need care. First, the least elements of $H_1,\dots,H_t$ must increase in this order and be smaller than the least element of every cell, so that the order of the classes of a compatible partition is determined by its trace. Second, \cref{thm:GR} is applied once for each $i$, successively, to obtain one $m$-partition $E$ of $[t]$ that works for all $i$.

\subsection{Hamming cubes and disambiguation}
Let $Q_n=\{0,1\}^n$ with the Hamming distance $d$. The following is the near-spanning radial Ramsey conjecture~\cite[Conjecture~6]{BKT26}.

\begin{theorem}\label{thm:cube}
For every $0<\varepsilon<1/2$ and every $m\ge1$ there is $N$ such that every symmetric colouring $c\colon Q_N\times Q_N\to\{0,1\}$ admits a map $\varphi\colon Q_m\to Q_N$ and an integer $\lambda\ge1$ with $\lambda m\ge(1-\varepsilon)N$ such that $d(\varphi(x),\varphi(y))=\lambda d(x,y)$ for all $x,y\in Q_m$, and $c(\varphi(x),\varphi(y))$ depends only on $d(x,y)$.
\end{theorem}

\begin{proof}
By~\cite[Theorem~21]{BKT26}, \cref{thm:main} implies \cref{thm:cube}.
\end{proof}

For $0<\varepsilon<1/2$, the Gap Hamming partial matrix $\GHD^N_\varepsilon$ has rows and columns indexed by $Q_N$, and its entry at $(x,y)$ is $0$ if $d(x,y)\le\varepsilon N$, $1$ if $d(x,y)\ge(1-\varepsilon)N$, and $\star$ otherwise. In~\cite[Theorem~2]{BKT26} we proved that for fixed $\varepsilon$ the minimum VC-dimension of a disambiguation of $\GHD^N_\varepsilon$ tends to infinity with $N$, and showed that this also follows from \cref{thm:cube}~\cite[Lemma~20]{BKT26}. \Cref{thm:main} thus gives a second proof of that theorem.

\section{Concluding remarks}\label{sec:remarks}

\subsection*{The dyadic version}
Kechris, Sokić and Todorčević also ask whether, when $k$ and $m$ are powers of two, $N$ can be chosen to be a power of two as well~\cite[Problem~7.4]{KST17}. This dyadic version corresponds to the Ramsey property of the class of finite homogeneous measure algebras with dyadic measures~\cite[Problem~5.2]{KST17}. By~\cite[Theorems~5.5 and~6.4]{KST17}, it would determine the universal minimal flow of the group of measure-preserving homeomorphisms of the Cantor space. Our proof gives $N=WU$, where $U$ is a product of integers provided by \cref{thm:DB}, and does not control the arithmetic of $N$.

\begin{problem}
Let $k\le m$ be powers of two and $r\ge1$. Is there a power of two $N$ for which the conclusion of \cref{thm:main} holds?
\end{problem}

\subsection*{Bounds}
The integer $N$ produced by our proof is very large: it comes from $S(t,k)$ successive applications of \cref{thm:DB}, where $t$ is given by the Graham--Rothschild theorem and $S(t,k)$ is a Stirling number of the second kind. For $r=2$, $k=2$ and $m=4$, the computation reported in~\cite[Remark~7.5]{KST17} shows that $N=8$ suffices. It would be interesting to determine the order of growth of the least admissible $N$, already for $k=2$ and $m=4$.

% \subsection*{Acknowledgements}

\end{document}